\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[left=27mm,right=27mm,top=25mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The exact nilpotency-class threshold for the Ingleton inequality},
 pdfauthor={a1gaoshanlaiyige},pdfsubject={Finite groups and information inequalities}}

\newtheorem*{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{The exact nilpotency-class threshold\\for the Ingleton inequality}
\author{a1gaoshanlaiyige}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Every finite group of nilpotency class at most three satisfies the
Ingleton inequality for every quadruple of subgroups. A group of
order $2^{21}$ and class four has product ratio two. To prove the
lower bound we solve two equations in the abelianization. The two
remaining errors give maps with the same polarization. A cyclic
commutator identity and descent by central characters produce one
large fiber on which a required commutator vanishes. This avoids
division by two or three and works at arbitrary exponent. We give
Lean proofs of the universal bound and the class-four example.
\end{abstract}

\section{Statement}

For subgroups $H_1=A,H_2=B,H_3=C,H_4=D$ of a finite group $G$, write $H_{ij}$ and $H_{ijk}$ for intersections. Set
\[
 R=H_{12},\qquad X=H_{13},\qquad Y=H_{14},\qquad
 S=H_{23},\qquad T=H_{24}.
\]
The group form of the Ingleton inequality is
\[
 |R|\,|X|\,|Y|\,|S|\,|T|
       \le |A|\,|B|\,|H_{34}|\,|H_{123}|\,|H_{124}|.                 \tag{1}
\]
Call the quotient of the left by the right side the ratio.

\begin{theorem} Every finite group of nilpotency class at most three satisfies (1) for every four subgroups. The bound is sharp. There is a group of class four and order $2^{21}$ with ratio two.
\end{theorem}

The minimum here concerns the class. We make no claim about the
least order. We use $\gamma_1(G)=G$ and $\gamma_{i+1}(G)=[\gamma_i(G),G]$.
For context, if $g$ is uniform on $G$, the entropy of the tuple
$(gH_i)_{i\in I}$ is $\log[G:\bigcap_{i\in I}H_i]$.
Thus (1) is the Ingleton inequality for these coset variables.

Paajanen \cite[Corollary~2.13]{paajanen} covers finite $p$-groups
of class strictly less than $p$. For the difficulty in an earlier
general argument see \cite[p.~3]{paajanen} and \cite[\S3.3.1]{boston}.
Craven \cite[\S5]{craven} asks whether nilpotent groups can violate (1).
For related obstructions in odd order see \cite{mergen}.
Sections 2--6 prove the lower bound directly, including at the small
primes. Section 7 verifies the binary case of the augmentation-ideal
construction of \cite[manuscript 001, \S5]{notes}. The lower bound is
independent of that construction.

\section{Minimality and the count in the abelianization}

Suppose the first assertion fails and take a counterexample of least group order among those with class at most three. We first justify two reductions, cf.\ \cite[\S3 and Proposition~5.3]{craven}.
\[
 H_i\cap Z(G)=1,\qquad \langle H_i,H_j\rangle=G\quad(i\ne j).          \tag{2}
\]

For the first reduction, let a nontrivial central subgroup $N$ lie in \emph{one of the four subgroups}. Enlarge them one at a time by $N$, starting with $A,B$. In the step $A\to AN$, if $N\le B$, the order of $R$ grows by the full factor $[AN:A]$ and the growth factors of $X,Y$ dominate those of the two triple intersections, respectively. If instead $N\le C$, the full factor is supplied by $X$ and $R,Y$ control the growth of $H_{123},H_{124}$ respectively. The case $N\le D$ is symmetric. If $N\le A$ the step does nothing. These comparisons use $[V\cap K:U\cap K]\le[V:U]$ for $U\le V$, by the injection $u(U\cap K)\mapsto uU$ of left cosets, with $u\in V\cap K$. Likewise for $B$. Now enlarging $C$ by $N$ grows each of $X,S,H_{123}$ by $[CN:C]$, and $H_{34}$ by at most that factor. The same argument applies to $D$. A strict violation persists. Quotienting by $N$ now divides each side of (1) by $|N|^5$, a contradiction.

For the second reduction, intersect all four subgroups with $M=\langle H_i,H_j\rangle$. If $A,B$ are in $M$, no numerator factor shrinks. If $A,C$ are in $M$, only $T$ can shrink there and its loss factor is at most that of $B$ on the right. If $C,D$ are in $M$, only $R$ can shrink there, by a factor at most that of $A$. The other cases follow by symmetry. Again strict violation persists. Both operations preserve the class bound.

Use the convention $[u,v]=uvu^{-1}v^{-1}$. Put
\[
 W=[G,G],\qquad Z=[W,G]\le Z(G),\qquad W_i=W\cap H_i .
\]
For $w\in W$, the function $g\mapsto[w,g]$ is a homomorphism into the center, so $W$ is abelian. Furthermore,
\[
          [W_i,H_i]=1,\qquad W_i\cap W_j Z=1\quad(i\ne j).             \tag{3}
\]
Indeed the first commutator lies in $H_i\cap Z$. An element in the stated intersection centralizes both $H_i,H_j$, hence is central and by (2) trivial. Each $H_i$ has class at most two. Each edge group $H_{ij}$ injects into $G/W$ and is abelian.

Define the following finite abelian groups, using bars for images in $G/W$.
\[
 \begin{aligned}
 E&=R\oplus X\oplus S\oplus Y\oplus T,\\
 L&=\{f=(x,y,z,t,k)\in E:
         \ \bar t=\bar x+\bar y,\ \bar k=\bar x-\bar z\}.
 \end{aligned}
\]
Here $z$ denotes the $S$ entry. Addition in $E$ means componentwise group multiplication. Since the two equations take values in $A/W_1$ and $B/W_2$, we have
\[
          |L|\ge\frac{|E|}{|A|\,|B|}\,|W_1|\,|W_2|.                    \tag{4}
\]
The actual discrepancies in the two vertex groups, \emph{with the order as written}, are
\[
               a_f=x_f y_f t_f^{-1}\in W_1,\qquad
               b_f=x_f z_f^{-1} k_f^{-1}\in W_2 .                    \tag{5}
\]
We will find at least $|L|/(|W_1|\,|W_2|)$ tuples on which $a_f,b_f$ are fixed and $[a_f,z_f]=1$. They need not form a subgroup.

\section{The cyclic identity}

Write the abelian groups $W,Z$ additively when computing commutators or polarizations. For $f,g\in L$ put
\[
 P_{fg}=[x_f,y_g],\qquad Q_{fg}=[x_f,z_g],\qquad
 M_{fg}=[y_f,z_g],\qquad N_{fg}=[t_f,k_g].
\]
Each is biadditive into its own $W_i$ in the displayed order. Both entries lie in the corresponding vertex, where commutators are central.

\begin{lemma} All four maps are symmetric, and
\[
 a_{f+g}-a_f-a_g=P_{fg},\qquad b_{f+g}-b_f-b_g=-Q_{fg}.               \tag{6}
\]
There is a triadditive map $u:L^3\to Z$ with
\[
 u(f,g,h)=[P_{fg},z_h]=-[Q_{fg},y_h]=[M_{fg},x_h]                  \tag{7}
\]
satisfying
\[
                   u(f,g,h)+u(g,h,f)+u(h,f,g)=0.                   \tag{8}
\]
\end{lemma}

\begin{proof}
We have
\[
             t_f=x_f y_f a_f^{-1},\qquad k_f=x_f z_f^{-1} b_f^{-1}
\]
by (3) and (5), as $a_f$ commutes with $t_f$ and $b_f$ with $k_f$. Since the $t$ entries commute with one another, expanding $[t_f,t_g]$ in $A$ gives $P_{fg}-P_{gf}=0$. Similarly $[k_f,k_g]=0$ gives symmetry of $Q$. Moving $x_g$ past $y_f$ or $z_f^{-1}$ in the discrepancies for $f+g$ produces $P_{gf}$ and $-Q_{gf}$, respectively. Symmetry gives (6).

Modulo $Z$, commutators depend bilinearly on the inputs in $G/W$. Expanding $[x_f y_f,x_g z_g^{-1}]$ gives
\[
                N_{fg}+P_{fg}+Q_{fg}+M_{fg}\equiv0\pmod Z .         \tag{9}
\]
Exchange $f,g$ and subtract. By (3), $N_{fg}-N_{gf}\in W_4\cap W_3Z$ is zero. Then $M_{fg}-M_{gf}\in W_3\cap Z$ is also zero. Thus symmetry holds in $W$ itself.

Bracket (9) separately with $t_h$ and $k_h$. There is no error in either identity since $Z$ is central. The $N$ term vanishes both times. By (3) we can use $x_h y_h$ and $x_h z_h^{-1}$ for the last arguments, since $W$ is abelian. The remaining equations are
\[
        [Q_{fg},y_h]+[M_{fg},x_h]=0,\qquad
       -[P_{fg},z_h]+[M_{fg},x_h]=0.
\]
These give (7) and triadditivity. For the commutator convention here, the class-three Jacobi identity is
\[
             [[v,w],r]+[[w,r],v]+[[r,v],w]=0.
\]
Indeed, reorder $vwr$ into $rwv$, starting with the left or the right adjacent pair. Besides the same three commuting pair commutators moved to the front, the first procedure gives $[w,[v,r]]$ and the second gives $[v,[w,r]]+[r,[v,w]]$. Equality gives the identity. Apply it to $x_f,y_g,z_h$ and use (7) and symmetry in the first two arguments. This proves (8).
\end{proof}

\section{The linear difference and its symmetry}

Use the two homomorphisms into the \emph{same} group of functions
\[
 \begin{aligned}
 \phi_1: W_1\longrightarrow\operatorname{Hom}(L,Z),&\qquad
                      \phi_1(w)(g)=[w,z_g],\\
 \phi_2: W_2\longrightarrow\operatorname{Hom}(L,Z),&\qquad
                      \phi_2(w)(g)=[w,y_g].
 \end{aligned}
\]
Put $V_i=\operatorname{im}\phi_i$ and
\[
                 \alpha_f=\phi_1(a_f),\qquad \beta_f=\phi_2(b_f).
\]
They vanish at zero. By (6) and (7) they have the same biadditive polarization.
\[
 \alpha_{f+g}-\alpha_f-\alpha_g
 =\beta_{f+g}-\beta_f-\beta_g=U(f,g),\qquad U(f,g)(h)=u(f,g,h).        \tag{10}
\]
In particular $\Delta(f)=\alpha_f-\beta_f$ is additive.

\begin{lemma} One has
\[
                            \Delta(f)(g)=\Delta(g)(f).              \tag{11}
\]
\end{lemma}

\begin{proof}
We compute the central quantity on the left of (9), this time without passing to a quotient. With outputs written additively in $W$, the exact product identities are
\[
 [vw,r]=[v,r]+[w,r]+[v,[w,r]],\qquad
 [v,wr]=[v,w]+[v,r]+[w,[v,r]].
\]
Consequently appending $a_f^{-1}$ and $b_g^{-1}$ respectively to $x_f y_f$ and $x_g z_g^{-1}$ adds to their commutator just
\[
 -[a_f,x_g z_g^{-1}]-[x_f y_f,b_g]=\alpha_f(g)+\beta_g(f).
\]
Indeed each added term is central and $[W,W]=1$. To compute the uncorrected commutator, first
\[
 [x_f y_f,x_g]=-P_{fg},\qquad
 [x_f y_f,z_g^{-1}]=-Q_{fg}-M_{fg}+u(f,g,f).
\]
Here the brackets with $z_g^{-1}$ of the two individual factors are calculated in $B,C$ respectively. The extra term is $[x_f,-M_{fg}]$. Combining the two formulas adds
$[x_g,-Q_{fg}-M_{fg}]=u(f,g,g)$. We have proved
\[
 N_{fg}+P_{fg}+Q_{fg}+M_{fg}
     =\alpha_f(g)+\beta_g(f)+u(f,g,f)+u(f,g,g).
\]
All four terms on the left are symmetric, and so is the sum of the last two on the right. This gives (11).
\end{proof}

\section{Descent by a central character}

The following counting lemma uses only finite abelian groups. It does not suppose that a polar map determines the quadratic map, or even that a quadratic map is homogeneous.

\begin{lemma} Let $L,Z$ be finite abelian groups and $V_1,V_2$ subgroups of $\operatorname{Hom}(L,Z)$. Suppose $\alpha:L\to V_1,\ \beta:L\to V_2$ vanish at zero and satisfy (10) for some $U:L^2\to\operatorname{Hom}(L,Z)$, the cyclic identity (8) for $u(f,g,h)=U(f,g)(h)$, and (11). For some fixed $v\in V_1\cap V_2$, at least
\[
                             \frac{|L|}{|V_1|\,|V_2|}
\]
elements $f\in L$ satisfy both
\[
                        \alpha_f=\beta_f=v,\qquad v(f)=0.           \tag{12}
\]
\end{lemma}

\begin{proof}
Put $I=V_1\cap V_2$, $M=\Delta(L)$, $L_0=\ker\Delta$ and $K=I\cap M$.
Every $w\in K$ vanishes on $L_0$. Indeed if $w=\Delta(x)$ and $f\in L_0$,
then $w(f)=\Delta(f)(x)=0$ by (11). Since $I+M\le V_1+V_2$, we have
\[
 |V_1|\,|V_2|=|I|\,|V_1+V_2|
 \ \ge\ |I|\,|I+M|
 \ =\ \frac{|M|\,|I|^2}{|K|}.                                     \tag{13}
\]

Start with $F=L_0,J=I$. Maintain subgroups
\[
 F\le L_0,\qquad K\le J\le I,\qquad
             \alpha_f=\beta_f\in J\quad(f\in F).                   \tag{14}
\]
In particular $U(F,F)\subseteq J$ by (10). Every member of $J$ retains its full domain $L$.

If every element of $J$ vanishes on $F$, stop. Otherwise put $m=\exp(Z)\exp(J)$ and choose a character $\chi:Z\to\mathbb Z/m\mathbb Z$ nonzero on some $w(f)$ with $w\in J,f\in F$. This is possible by the decomposition of a finite abelian group into cyclic groups. Set
\[
 \begin{aligned}
 J'&=\{w\in J: \chi(w(h))=0\text{ for all }h\in F\},\\
 F'&=\{f\in F: \chi(w(f))=0\text{ for all }w\in J\}.
 \end{aligned}
\]
We have $r=[J:J']>1$, $K\le J'$ and $[F:F']\le r$. Indeed the last quotient injects by evaluation into $\operatorname{Hom}(J/J',\mathbb Z/m\mathbb Z)$ of order $r$, since $m$ is divisible by the exponent of $J/J'$. This is the first index loss.

For $f,g\in F'$ and every $h\in F$, (8) gives
\[
     \chi(U(f,g)(h))=-\chi(U(g,h)(f))-\chi(U(h,f)(g))=0,
\]
because $U(g,h),U(h,f)$ belong to $J$. Hence $U(F',F')\subseteq J'$. On $F'$ the function $f\mapsto\alpha_f+J'$ into $J/J'$ is now additive by (10). Its kernel $F''$ has index at most $r$ in $F'$. This is the second index loss. Replace $(F,J)$ by $(F'',J')$. Then (14) holds again.

We used the character and the quotient only to obtain two subgroups. On them the unmodified $\alpha,\beta,U$ still satisfy the original identities. Evaluating (8) on three elements of the new $F$ is literally evaluating the old identity on those elements. In particular no choice of lifts, polarization by division, or exponent assumption enters a subsequent step.

The orders of the $J$ groups strictly decrease. At termination, multiplying the index bounds for successive steps gives
\[
                    [L_0:F]\le (|I|/|J|)^2.
\]
Group the elements of $F$ by the value of $\alpha_f=\beta_f$. At least $|F|/|J|$ elements have one common value $v\in J$ and $v$ vanishes on all of $F$. The full cost is
\[
 [L:F]\,|J|\le \frac{|M|\,|I|^2}{|J|}
       \le \frac{|M|\,|I|^2}{|K|}\le |V_1|\,|V_2|                \tag{15}
\]
by (13) and (14). This proves (12).
\end{proof}

\section{The last fiber}

Apply Lemma~3 to the two functions in Section~4. Over the chosen $v$, at most $|\ker\phi_1|\,|\ker\phi_2|$ different pairs $(a_f,b_f)$ can occur. Apply the pigeonhole principle once more. On some set $\mathcal F$ they have fixed values $a,b$, and
\[
 |\mathcal F|\ \ge\ \frac{|L|}{|V_1|\,|V_2|\,|\ker\phi_1|\,|\ker\phi_2|}
       =\frac{|L|}{|W_1|\,|W_2|}\ \ge\ \frac{|E|}{|A|\,|B|}.        \tag{16}
\]
Also $[a,z_f]=v(f)=0$ additively in $Z$, so $a$ commutes with $z_f$ for each such tuple.

Return to multiplicative notation. Form
\[
                     c_f=z_f y_f\in C,\qquad e_f=k_f^{-1}t_f\in D.
\]
The order in these expressions matters. By (3) and (5), $k_f^{-1}=b z_f x_f^{-1}$ and $t_f=x_f y_f a^{-1}$ on $\mathcal F$. Hence
\[
         e_f=b z_f x_f^{-1}x_f y_f a^{-1}=b a^{-1} c_f,             \tag{17}
\]
since $a$ commutes with $z_f$ and, by (3), with $y_f$. Thus $c_f\in C\cap a b^{-1}D$. Given any $c_0$ in this intersection, the intersection is $c_0(C\cap D)$, of size $|H_{34}|$.

Given such a value, there are at most $|S\cap X|=|H_{123}|$ ways to factor it as $z_f y_f$. Two choices give $z_f'^{-1}z_f=y_f'y_f^{-1}\in S\cap X$. Now $e_f$ is already fixed by (17) and has at most $|T\cap Y|=|H_{124}|$ factorizations as $k_f^{-1}t_f$ by the same argument. Finally $x_f=a t_f y_f^{-1}$ is determined. Hence
\[
              |\mathcal F|\le |H_{34}|\,|H_{123}|\,|H_{124}|.
\]
Together with (16) this contradicts the strict violation. This finishes the proof for class at most three.

\section{The first possible class}

For completeness, specialize the augmentation-ideal example cited in Section~1. Let $P=\mathbb F_2^3$. Write $(e_i)_{i\in P}$ for the basis of the group algebra $\mathbb F_2[P]$ and $J$ for the augmentation ideal (coefficient sum zero). Put $V=\mathbb F_2\oplus P$, $v_i=(1,i)$. On $J\times J\times V$ use
\[
 (x,y,z)(x',y',z')=(x+x',y+y',z+z'+\textstyle\sum_i x_i y'_i v_i).
\]
Bilinearity gives associativity and the inverse is $(x,y,z+\sum_i x_i y_i v_i)$. A shift $k\in P$ translates both arrays by $e_i\mapsto e_{i+k}$ and acts on $V$ by $(c,w)\mapsto(c,w+ck)$. These are automorphisms since $v_i\mapsto v_{i+k}$. Thus $V$ is central in the base, and the action fixes $0\oplus P$ pointwise. The semidirect product by this action has order $2^{7+7+4+3}=2^{21}$.

At shift $k$ take the following four sets of base components, with $x,y$ ranging over $J$.
\[
 \begin{array}{c|l}
 A&(x,0,0)\\
 B&(0,y,0)\\
 C&(e_0+e_k,y,y_0 v_0)\\
 D&(x,e_0+e_k,x_k v_k).
 \end{array}
\]
The first two give subgroups. The last two result by conjugating $B$ by $(e_0,0,0)$ and $A$ by $(0,e_0,0)$ respectively, in the larger construction with the entire group algebra in place of $J$. Indeed the right conjugating element is translated by $k$ in the product. The displayed third coordinates are exactly the bilinear cross terms. The conjugates lie in the smaller group.

Each subgroup has order $2^{10}$. The intersections $R,X,T$ have one element per shift. The intersections $Y,S$ require shift zero and a zero at the origin of the remaining free array, giving $2^6$ choices each. Both triples in (1) are trivial. For $C\cap D$ a nonzero shift would require $v_0=v_k$. At zero shift only the identity works. Here are all ten factors of (1), with the last column giving their products.
\begin{center}
\begin{tabular}{@{}lccccc r@{}}
\toprule
Left & $|R|$ & $|X|$ & $|Y|$ & $|S|$ & $|T|$ & Product\\
& $8$ & $8$ & $64$ & $64$ & $8$ & $2^{21}$\\
\midrule
Right & $|A|$ & $|B|$ & $|H_{34}|$ & $|H_{123}|$ & $|H_{124}|$ & Product\\
& $1024$ & $1024$ & $1$ & $1$ & $1$ & $2^{20}$\\
\bottomrule
\end{tabular}
\end{center}
The ratio is therefore two. It remains to verify the class.

Finally $J^4=0$ and $J^3$ is the line spanned by the constant array $\mathbf1=\sum_i e_i$. Indeed the algebra is generated by the three $e_{b_j}-1$ for a basis $(b_j)$ of $P$, with their squares zero, and the product of all three is $\mathbf1$. Modulo the normal subgroup $V$, the second and third lower central terms are respectively $J^2\times J^2$ and $J^3\times J^3$, with zero shift. Indeed, the base becomes abelian, and commutation with translations multiplies each array by the generators of $J$. Thus a third-term element has constant arrays. Commuting it with the base has output in $0\oplus P\le V$, by the coefficient-sum condition on $J$. Commuting it with any translation has output there too, by the shear on $V$. This subgroup is central. To see that the fourth term is nonzero, commute a third-term lift of $(\mathbf1,0)$ with the second axis at $e_i+e_0$ for $i\ne0$. The result is $v_i+v_0\ne0$. Thus the class is exactly four, completing the proof of the theorem. \hfill\(\square\)

\newpage
\section*{Formal verification and provenance}
\small
The proof sources and check scripts for Lean 4.26.0 are available at
\begin{center}
\url{https://a1gaoshanlaiyige.github.io/math-research-notes/threshold/}
\end{center}
\noindent
In the \texttt{Threshold} namespace, \texttt{class\_bound} proves (1) for
arbitrary subgroups under the class bound. The theorem \texttt{threshold}
states that a finite nilpotent example of class at most $n$ violating (1)
exists if and only if $4\le n$. The declarations \texttt{Binary.cardG},
\texttt{binary\_class} and \texttt{Binary.ratio\_two} give the order, class
and exact ratio of the same example. The single statement
\texttt{exact\_witness} combines the order, class, four subgroup orders,
both products and the strict violation. Mathlib indexes the lower central
series from zero. Its term with index $j$ is $\gamma_{j+1}$ here.

The main proof steps have separate declarations. The declaration
\texttt{by\_reduction} handles (2). The proof of \texttt{collect}
establishes both polarizations, the cyclic identity and the symmetry
of the difference. The lemma \texttt{descent} supplies the common
fiber under the hypotheses of Lemma~3, and \texttt{fixed\_fiber}
controls the further loss in (16). The last count is
\texttt{Diagram.fiber\_upper}.

The formal proof takes the whole center as the target in the
character argument. It uses translation differences to check the class
of the binary example. The formal statements cover the theorem and the
witness. They do not certify every sentence or the literature review.
Separate Python computations on the binary and ternary examples are
finite checks and play no role in the universal bound.

This paper revises manuscript 002 and the binary example in manuscript
001 of \cite{notes}. The contributor took part in the original research
and verification. The archive records AI assistance. OpenAI Codex
(GPT-6) prepared this English revision, developed the Lean proofs,
wrote the finite checks and compared the references. Full human
verification of this revision and the formalization has not been
established. No external peer review or priority is claimed.

\smallskip
{\footnotesize \copyright\ 2026 a1gaoshanlaiyige.
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\end{document}